\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{005}
\newcommand{\PLversion}{1.0.5}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\definecolor{mint}{HTML}{CDE8DE}
\definecolor{cream}{HTML}{F9E8B8}
\fi
\hypersetup{pdftitle={Twenty-Two Outcomes for Chomp on Interval-Generated Numerical Semigroups},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Chomp on interval-generated semigroups, with winning openings and repeated position profiles for the 22 bounded entries.},
  pdfkeywords={Chomp, numerical semigroups, poset games, minimax, proof certificates, MSC 91A46, 20M14}}
\newcommand{\Spos}{S_{>0}}

\newcommand{\sourceurl}{https://github.com/troytsv/project-lemma/tree/interval-semigroup-chomp-v1.0.5/problems/005-interval-semigroup-chomp}
\title{Twenty-Two Outcomes for Chomp on\\Interval-Generated Numerical Semigroups}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}

\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\newcommand{\tile}[3]{\begingroup\setlength{\fboxsep}{2.1pt}\PLbox{#1}{\makebox[2.45em]{\strut\PLpaint{#2}{#3}}}\endgroup}
\newcommand{\gone}[1]{\tile{ice}{gray}{#1}}
\newcommand{\live}[1]{\tile{mint}{sea}{#1}}
\newcommand{\late}[1]{\tile{sea}{white}{\textbf{#1}}}
\newcommand{\hit}[1]{\tile{hot}{white}{\textbf{#1}}}
\ifdefined\XeTeXversion\else\definecolor{gray}{HTML}{50575C}\fi
\begin{document}
\maketitle
\begin{abstract}
Garc\'{i}a-Marco and Knauer's Table~1 gives only a bounded opening search
for twenty-two numerical semigroups generated by intervals. The outcome
table here gives nine winning openings for the first player and thirteen
second-player wins. For the latter, a checked finite prefix and two
equal windows of complete position profiles cover every opening of the
infinite game. The proof works with legal suffixes and derives every
move from the semigroup generators. A separate minimax program rebuilds
the finite positions as sets of integers and checks 11,313,412 positions
and 205,457,632 transitions.
Lean~4 verifies all twenty-two game outcomes.
\end{abstract}
\PLsubjects{Chomp, numerical semigroups, poset games, minimax, proof certificates}{91A46, 20M14}

\section{The bounded entries}
Let \(S=\langle a,a+1,\ldots,a+k\rangle\subseteq\mathbb N\) for
positive integers \(a,k\). The order on \(S\) is given by
\(x\leq_S y\) when \(y-x\in S\). A move at \(x\) removes \(x+S\)
from the surviving position. Taking \(0\) loses immediately, so we
keep only the positive available elements and treat an empty position
as losing for the player to move. Alice starts. Her first positive
move \(m\) leaves the positive part of the finite Ap\'ery set
\(S\setminus(m+S)\).

For \(S=\langle8,9,10,11,12\rangle\), an opening at \(8\) leaves
\(9,10,11,12,21,22,23\) available. The finite check shows that
Bob's reply \(21\) in Figure~\ref{fig:board} leaves Alice a losing position.
\begin{center}\small
\mbox{\hit{8}\ \live{9}\ \live{10}\ \live{11}\ \live{12}\ \gone{--}\ \gone{--}\ \gone{--}}\\[3pt]
\mbox{\gone{16}\ \gone{17}\ \gone{18}\ \gone{19}\ \gone{20}\ \late{21}\ \live{22}\ \live{23}}
\end{center}
\figtitle{fig:board}{Two rows of eight consecutive integers. The dashes are the gaps \(13,14,15\).
Playing \(\mathbf8\) removes \(8\), \(16\)--\(20\) and every integer from \(24\) on. The seven survivors include Bob's reply \(\mathbf{21}\).}

Garc\'{i}a-Marco and Knauer give unconditional winners for many interval
semigroups and a general decision method
\cite[Remark~5.5 and Theorem~6.5]{gmkn}. In their Table~1, a bound
\(b\) attached to a Bob entry means Bob wins against every opening
tested through \(b\). Table~\ref{tab:outcomes} addresses precisely those
twenty-two bounded entries. An Alice entry specifies a winning
opening. A Bob entry quantifies over every legal first move.
\begin{theorem}\label{thm:table}
For each pair \((a,k)\) listed in Table~\ref{tab:outcomes}, the
outcome stated there holds for Chomp on
\(\langle a,\ldots,a+k\rangle\). For an Alice entry, the displayed
opening is legal and leaves Bob a losing position.
\end{theorem}

\newpage
\begin{table}[!t]
\centering
\refstepcounter{table}\label{tab:outcomes}
{\small\noindent\textbf{Table~\thetable.} Outcomes for the bounded entries of Table~1 of \cite{gmkn}. Alice's certificate is a winning opening. Bob's \((l,u;g)\) gives the two window starts and their common length.\par}\smallskip
\begin{tabular}{rrrll}
\hline
\(a\)&\(k\)&Earlier bound&Outcome&Certificate \\
\hline
7&3&49&Alice&50\\
8&4&43&Bob&\((42,58;15)\)\\
9&5&41&Bob&\((67,91;17)\)\\
10&3&40&Alice&55\\
10&5&40&Bob&\((66,87;19)\)\\
10&6&47&Bob&\((43,87;19)\)\\
11&5&42&Alice&97\\
11&7&43&Bob&\((83,113;21)\)\\
12&3&43&Alice&88\\
12&4&50&Alice&171\\
12&6&44&Bob&\((64,88;23)\)\\
12&7&36&Bob&\((78,103;23)\)\\
12&8&50&Bob&\((118,170;23)\)\\
13&3&39&Alice&87\\
13&5&46&Alice&61\\
13&7&37&Alice&163\\
13&9&37&Bob&\((99,135;25)\)\\
14&5&42&Alice&152\\
14&7&42&Bob&\((92,123;27)\)\\
14&8&49&Bob&\((58,328;27)\)\\
14&9&40&Bob&\((90,119;27)\)\\
14&10&50&Bob&\((140,200;27)\)\\
\hline
\end{tabular}
\end{table}

\section{Positions, labels and repetition}
\paragraph{The \((8,4)\) row.}
The earlier search stopped at \(43\). The certificate
\((42,58;15)\) compares rows \(42\)--\(56\) with rows \(58\)--\(72\).
Each row records the outcome for the player to move in every legal
position with the same least omitted positive element of \(S\). The finite
check covers every legal opening through \(72\). The proof below
uses the matching profiles to carry Bob's winning label to all
later openings.

For a listed semigroup write \(G=\mathbb N\setminus S\), and let
\(g=\max G\). Each
position after a positive move is a down-set of \(S\), with zero
excluded from its playable elements. If \(x\) is the least omitted
positive element of \(S\), the position has the form
\[
  P(x,C)=\{y\in\Spos : y<x\}\;\cup\;\{x+d:d\in C\},
  \qquad C\subseteq G.
\]
Indeed, a surviving \(y>x\) with \(y-x\in S\) would force \(x\)
to survive. A legal suffix \(C\) uses only offsets with \(x+d\in S\)
and is closed under available predecessors within those offsets.
These conditions suffice for \(P(x,C)\) to be a down-set. The full
position after an opening at \(x\) uses all such available offsets
in \(G\). This state description is the one in
\cite[Section~6]{gmkn}.

There are two orders of induction. A move at \(y<x\) replaces the
least omitted element by \(y\). A move at \(y>x\) leaves \(x\)
unchanged and strictly shrinks the suffix. Thus all positions can
be evaluated in increasing \(x\) and, within a row, in an order
in which strict subsets precede their supersets. The decision rule
is that a position loses exactly when every positive move leaves
a winning position. The empty position loses.

\newpage
\paragraph{Why a window of length \(g\) suffices.}
All survivors of an opening at \(y\) are at most \(y+g\).
Consequently, from \(P(x,C)\), a move at \(y<x-g\) produces the
full position after opening at \(y\). We check, before advancing
past each row except the final Alice row, that its full position
wins for the next player. Thus no such far move can lead to a
losing child. All other moves have \(x-g\le y\le x+g\). The proof
reconstructs those moves and their child suffixes from the
generators, checks the proposed labels, and checks the label of the
full position at each legal opening in the prefix.

For \((8,4)\), the gaps are \(1,\ldots,7,13,14,15\).
Figure~\ref{fig:repeat} aligns the two windows. The first new comparison is between rows 57 and 73.
\begin{center}
\small\setlength{\unitlength}{1pt}
\begin{picture}(454,100)
\PLat{26}{85}{First}\PLat{26}{64}{Second}
\PLbar{55}{77}{355}{16}{ice}\PLbar{55}{56}{355}{16}{ice}
\PLbar{272}{56}{18}{37}{mint}
\PLat{433}{85}{\PLpaint{hot}{\(\mathbf{57}\)}}
\PLat{433}{64}{\PLpaint{hot}{\(\mathbf{73}\)}}
\PLbar{416}{56}{1}{37}{hot}
\PLat{65}{85}{42}
\PLat{65}{64}{58}
\PLat{89}{85}{43}
\PLat{89}{64}{59}
\PLat{113}{85}{44}
\PLat{113}{64}{60}
\PLat{137}{85}{45}
\PLat{137}{64}{61}
\PLat{161}{85}{46}
\PLat{161}{64}{62}
\PLat{185}{85}{47}
\PLat{185}{64}{63}
\PLat{209}{85}{48}
\PLat{209}{64}{64}
\PLat{233}{85}{49}
\PLat{233}{64}{65}
\PLat{257}{85}{50}
\PLat{257}{64}{66}
\PLat{281}{85}{51}
\PLat{281}{64}{67}
\PLat{305}{85}{52}
\PLat{305}{64}{68}
\PLat{329}{85}{53}
\PLat{329}{64}{69}
\PLat{353}{85}{54}
\PLat{353}{64}{70}
\PLat{377}{85}{55}
\PLat{377}{64}{71}
\PLat{401}{85}{56}
\PLat{401}{64}{72}
\PLat{26}{34}{51}\PLat{26}{17}{67}
\PLbar{55}{32}{365}{4}{ice}
\PLbar{60}{29}{2.35}{10}{sea}
\PLbar{75}{29}{2.35}{10}{sea}
\PLbar{90}{29}{2.35}{10}{sea}
\PLbar{180}{29}{2.35}{10}{sea}
\PLbar{195}{29}{2.35}{10}{sea}
\PLbar{210}{29}{2.35}{10}{sea}
\PLbar{222.5}{29}{2.35}{10}{sea}
\PLbar{260}{29}{2.35}{10}{sea}
\PLbar{275}{29}{2.35}{10}{sea}
\PLbar{290}{29}{2.35}{10}{sea}
\PLbar{300}{29}{2.35}{10}{sea}
\PLbar{315}{29}{2.35}{10}{sea}
\PLbar{330}{29}{2.35}{10}{sea}
\PLbar{342.5}{29}{2.35}{10}{sea}
\PLbar{55}{15}{365}{4}{ice}
\PLbar{60}{12}{2.35}{10}{sea}
\PLbar{75}{12}{2.35}{10}{sea}
\PLbar{90}{12}{2.35}{10}{sea}
\PLbar{180}{12}{2.35}{10}{sea}
\PLbar{195}{12}{2.35}{10}{sea}
\PLbar{210}{12}{2.35}{10}{sea}
\PLbar{222.5}{12}{2.35}{10}{sea}
\PLbar{260}{12}{2.35}{10}{sea}
\PLbar{275}{12}{2.35}{10}{sea}
\PLbar{290}{12}{2.35}{10}{sea}
\PLbar{300}{12}{2.35}{10}{sea}
\PLbar{315}{12}{2.35}{10}{sea}
\PLbar{330}{12}{2.35}{10}{sea}
\PLbar{342.5}{12}{2.35}{10}{sea}
\end{picture}
\end{center}
\figtitle{fig:repeat}{The two windows for \((8,4)\). Corresponding rows differ by 16. Below, each strip shows all 146 legal suffixes of the indicated row, ordered by \(\sum_{d\in C}2^d\). The 14 dark marks are the losing positions.}

If Alice has a listed opening \(m\), its full position has a losing
label and the induction through row \(m\) supplies the result.
In a Bob row, all full positions in the prefix through \(u+g-1\)
are winning for the next player. The complete labels on legal
suffixes agree at rows \(l+i\) and \(u+i\) for
\(0\le i<g\), with \(g<l<u\). Above \(g\) the allowed
offsets are constant and a nearby move translated by \(u-l\)
has the same effect on the corresponding suffix. A far move
leaves an earlier full position, which is winning by induction.
At the next row, the preceding \(g\) rows therefore give the same
lower-child outcomes as their translates. Induction within the
row handles moves to strict suffix subsets. This propagates equal
profiles and winning full positions together. The repeated
opening labels alone would not determine the outcomes of all these
child suffixes. This is the use of repetition in
\cite[Theorem~6.5]{gmkn}, applied here to explicitly checked windows.

For instance, after the opening \(57\), a move at \(51\) leaves the suffix
\(\{1,2,3,4,5,7,13\}\) at row \(51\). The translated moves \(73,67\) leave
the same suffix at row \(67\). Their outcomes depend on the label of this proper subset of \(G\), one of the 146 entries in each strip of Figure~\ref{fig:repeat}.

\section*{Related work}

Table~\ref{tab:outcomes} settles the twenty-two bounded entries of \cite[Table~1]{gmkn}. The state encoding, general decidability and
repeated-window idea are due to Garc\'{i}a-Marco and Knauer.
Rivero Herrera studies Chomp on ordinal powers.
His Proposition~4.2 assumes a second-player win on the base poset
and maximal embedding dimension \cite{rivero}. It gives no verdict
for the ordinary cases in Table~\ref{tab:outcomes}. Historical priority for the twenty-two outcomes remains uncertain.

\section*{Concluding remarks}
The entries \((11,5)\) and \((13,7)\) give Alice the openings \(97\)
and \(163\). Both intervals end at \(2a-6\). Two such examples cannot
decide the eventual parity question in \cite[Conjecture~8.1]{gmkn}.
The separate argument in \cite{counterexample} gives the winning
opening \(11a-8\) for every odd \(a\ge39\) at that same offset.

\clearpage
\section*{Verification}

The independent checker regenerates the semigroup by sums of the
given generators, constructs boards using actual integers, and
computes each retained move by deletion of its upper set. Each
replayed row is compared in full with its archived outcome vector.
For the thirteen Bob entries, both windows are compared row by row.
The run used one Python process and took 59.345 summed minimax CPU
seconds on the recorded host. Some winning states need only one
successful move, so the transition count is the number of children
actually examined. Earlier far moves are covered by the induction
above. The checker rejects both a changed final opening label and
a displaced repeated-window start.

The Lean contracts use \texttt{Spec.WinsBy} for the nine Alice
statements and \texttt{Spec.SecondWins} for the thirteen Bob
statements, with the exact arguments in Table~\ref{tab:outcomes}.
The first contract specifies a legal opening and a losing remainder.
The second gives a winning reply strategy after any legal opening
in the infinite game. The specifications use sums of lists of
generators and finite-play relations. The bridges link these to
physical deletion and finite-position loss, the checked recurrence,
and the suffix-window argument. The complete release gate includes a
clean Lean~4.36.0 replay, independent exact-type checks, and a
transitive axiom audit. The accepted axioms are propositional
extensionality, classical choice and quotient soundness.

In the \href{\sourceurl}{source archive}, run \texttt{python check\_profiles.py} against
\texttt{data/manifest.json}. The program checks the SHA-256 digest of
each of the twenty-two decompressed inputs. The original timings
are in \texttt{data/independent-replay.json}.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/interval-semigroup-chomp-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex computed the outcomes, developed the suffix and certificate proofs, wrote the Lean formalization and drafted the paper. Separate Codex sessions checked the certificates.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}